\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,top=.80in,bottom=.82in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{17568A}
\newcommand{\papertitle}{Linear independence of two odd-index Lambert sums}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={twinheterodox},
  pdftitle={\papertitle},pdfsubject={Irrationality and rational linear independence of Lambert sums at integer bases}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\oddpos}{\substack{d\ge1\\d\ {\rm odd}}}
\DeclareMathOperator{\ord}{ord}
\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 2, 2026}

\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}

\begin{abstract}
We prove that the sum of \(d^2/(2^d-1)\) over the positive odd integers
\(d\) is irrational. More generally, for each integer \(b\ge2\) we show
that \(1\) and the two sums of \(1/(b^d-1)\) and \(d^2/(b^d-1)\) over
those same indices are linearly independent over \(\Q\). In particular,
the sum with numerator \(d^2-r\) is irrational for every rational \(r\),
extending Krisman's result for \(r=1\).
\end{abstract}

\section{The question at base two}

Consider the two sums
\[
 A_2=1+\frac17+\frac1{31}+\frac1{127}+\cdots,\qquad
 B_2=1+\frac97+\frac{25}{31}+\frac{49}{127}+\cdots .
\]
Their denominators are \(2^d-1\) for \(d=1,3,5,\ldots\). The numerators
are \(1\) in \(A_2\) and \(d^2\) in \(B_2\).
Peter Borwein's 1991 theorem implies that \(A_2\) is irrational
\cite[p.~253]{borwein}.
Krisman proved that \(B_2-A_2\) is irrational \cite[Theorem~1.1]{integer}.
Could \(B_2\) itself be rational? If it were, \(B_2-A_2\) would still
be irrational. We prove that \(B_2-rA_2\) is irrational for every
rational \(r\), and that this holds at every integer base.
In particular, taking \(r=0\) shows that \(B_2\) itself is irrational.

\begin{theorem}\label{thm:main}
For each integer \(b\ge2\), let
\[
       A_b=\sum_{\oddpos}\frac{1}{b^d-1},\qquad
       B_b=\sum_{\oddpos}\frac{d^2}{b^d-1}.
\]
Then \(1,A_b,B_b\) are linearly independent over \(\Q\). In particular
\(\sum_{\oddpos}(d^2-r)/(b^d-1)\) is irrational for every \(r\in\Q\).
\end{theorem}

Borwein's theorem applies to \(A_b\) for every \(b\), since
\(A_b=b\sum_{n\ge1}((b^2)^n-b)^{-1}\) uses \(q=b^2\) and \(r=-b\).
The restriction to odd indices also relates two different bases. If
\(Z_j(b)=\sum_{d\ge1}d^{j-1}/(b^d-1)\), then removing the even terms gives
\begin{equation}\label{eq:two-bases}
 A_b=Z_1(b)-Z_1(b^2),\qquad B_b=Z_3(b)-4Z_3(b^2).
\end{equation}
Bundschuh and Väänänen \cite[Corollary~2]{bv} and, independently,
Zudilin \cite[corollary to Theorem~1]{zlog} proved independence of
\(1,Z_1(b),Z_1(b^2)\). Our earlier single-base theorem gives independence
of \(1,Z_1(b),Z_2(b),Z_3(b)\) \cite[Theorem~1]{mersenne}.\footnote{In the
notation \(M_j=\sum_{n\ge1}(b^n-1)^{-j}\) of that paper, geometric
series give \(Z_1=M_1\), \(Z_2=M_1+M_2\) and \(Z_3=M_1+3M_2+2M_3\).
The change of basis is invertible over \(\Q\).} The expression for
\(B_b\) in \eqref{eq:two-bases} uses \(Z_3\) at \emph{both} bases.
There is also a reciprocal-sum interpretation. Put
\(x_n=(b^n-b^{-n})^{-1}=b^n/(b^{2n}-1)\). Expanding
\((b^d-1)^{-1}=\sum_{n\ge1}b^{-nd}\) and summing over odd \(d\) first gives
\begin{equation}\label{eq:krisman}
 A_b=\sum_{n\ge1}x_n,\qquad B_b-A_b=8\sum_{n\ge1}x_n^3 .
\end{equation}
Krisman's integer-base theorem proves irrationality of the cube sum
\cite[Theorem~1.1]{integer}. Theorem~\ref{thm:main} gives independence
of \(1\) and the two sums on the right of \eqref{eq:krisman}.
Krisman proved the corresponding mixed-weight result for Lucas sums at
real quadratic units \cite[Theorem~1.1]{mixed}. That proof uses the
second real embedding of the quadratic field. At an integer base the
primes dividing \(b\) supply the needed divisibility.

Our proof starts with a putative rational value of \(uA_b+vB_b\)
for integers \(u,v\), not both zero.
Krisman's mixed determinant already supplies arbitrarily large nonzero
values that are small over the reals. Under rationality we want to
turn these values into integers of absolute value less than one. For
a determinant of size \(K\), real decay saves \(\tfrac29 K^3\log b\)
and divisibility supplies a further \(\tfrac56 K^3\log b\) to leading
order. The cost of clearing denominators must therefore stay below
\(2/9+5/6=19/18\) in the same units of \(K^3\log b\).
For the weight \(d^2-1\), Krisman constructed a common
denominator with cost below \(19/18\) \cite[Sections~3--6]{integer}.
To use it for every mixture we bound the determinant's poles with
\(1/b\) as a variable. The estimates at the roots of unity of order
greater than one control the leading cost. At the root \(1\), the
moment of the constant polynomial has a pole when the weight \(u+v\)
at \(d=1\) is nonzero. The coarse count there would require only one
extra factor \(\Phi_1(b)=b-1\), independent of \(K\) and equal to \(1\) at
\(b=2\). A sharper count of the rows that can contribute this pole
shows that the \emph{same denominator} works for every mixture.

\section{Encoding a rational relation}\label{sec:det}

Fix integers \(u,v\), not both zero, and write \(\xi=uA_b+vB_b\).
All the weights in this one number can be recovered from a quadratic
polynomial. With \(d=2k+1\), put
\[
 P(k)=u+v(2k+1)^2=ck(k+1)+h,\qquad c=4v,\quad h=u+v.
\]
Set \(t=1/b\), \(w=t^2\), and \(\theta=s\,d/ds\). The differential
operator \(c\theta(\theta+1)+h\) multiplies \(s^k\) by \(P(k)\).
Following \cite[Definition~2.3 and Lemma~2.4]{mixed}, set
\[
 L(g)=\sum_{n\ge1}t^n\big[(c\theta(\theta+1)+h)g\big](w^n)
\]
for \(g\) analytic in a neighborhood of \(|s|\le t\). On monomials
the geometric series gives the rational moments
\begin{equation}\label{eq:mom}
          \nu_k=L(s^k)=P(k)\frac{t^{2k+1}}{1-t^{2k+1}},\qquad k\ge0.
\end{equation}
There is one other family on which \(L\) is easy to compute. Define
\[
   \psi_n=t^n\left(\frac{h}{1-w^n}+\frac{2cw^n}{(1-w^n)^3}\right),
   \qquad S_a=\sum_{n=1}^a\psi_n,\quad S_0=0 .
\]
The generating function \(\sum_{k\ge0}P(k)x^k=h/(1-x)+2cx/(1-x)^3\)
gives \(\xi=\sum_{n\ge1}\psi_n\) by absolute convergence. Shifting
the index \(n\) in this identity gives
\begin{equation}\label{eq:tail}
          L\big((1-w^as)^{-1}\big)=t^{-a}(\xi-S_a),\qquad a\ge0.
\end{equation}
In particular \(u=-1,v=1\) gives \(h=0,c=4\) and explains the
factor \(8\) in \eqref{eq:krisman}.

For \(K\ge2\) put \(D_K(s)=\prod_{a=1}^K(1-w^as)\). Partial fractions
of \(s^{i+j}/D_K(s)\) involve only monomials and the simple poles in
\eqref{eq:tail}. Hence the only unknown number in any of their
\(L\)-values is \(\xi\). Introduce an indeterminate \(X\) and let \(L_X\)
map \(s^k\) to \(\nu_k\) and \((1-w^as)^{-1}\) to \(t^{-a}(X-S_a)\).
Extend \(L_X\) linearly to these partial fractions and define
\begin{equation}\label{eq:det}
      \Delta_K(X)=\det\!\left[L_X(s^{i+j}/D_K(s))\right]_{0\le i,j<K}.
\end{equation}
This is a polynomial of degree at most \(K\) with rational coefficients.
At \(X=\xi\) it is the moment determinant of the original functional.

The use of rationally modified moments goes back to Uvarov
\cite{uvarov}. Krattenthaler expresses the modified Hankel determinant
in terms of the original orthogonal polynomials and their Cauchy
transforms \cite[Theorem~1]{kratt}. Zudilin obtained cubic decay for
Hankel determinants in a \(q\)-logarithm irrationality argument
\cite[Section~4]{zgen}. A moving denominator with a second derivative
on a geometric lattice was used for \(Z_3(b)\) in \cite[Sections~1--2]{uplift}.
For the mixed functional above, Krisman proves
\cite[Propositions~3.1 and~6.1]{mixed}
\begin{align}
 |\Delta_K(\xi)|&\le \exp\!\big(-\tfrac29 K^3\log b+O_{b,c,h}(K^2)\big),
                                                       \label{eq:real}\\
 \Delta_K(\xi)&\ne0\quad\text{for infinitely many }K. \label{eq:nonzero}
\end{align}
Krisman's geometric weight \(\rho^n\) is \(t^n\) here, and \(w=t^2\).
The two estimates hold for
\(0<t\le(\sqrt5-1)/2\), which includes \(t=1/b\).
For \eqref{eq:real}, triple zeros at the early lattice points \(w^n\)
make their contributions vanish even after two differentiations.
For \eqref{eq:nonzero}, the Cauchy transform \(L((z-s)^{-1})\) has
a pole at every \(w^n\), of order three for \(c\ne0\) and order one
otherwise. Eventual vanishing of the determinants in \eqref{eq:det}
would, by the interpolation argument of \cite[Proposition~6.1]{mixed},
make this transform rational. It remains to turn \(\Delta_K(\xi)\) into
an integer while preserving enough of the decay in \eqref{eq:real}.

\section{Divisibility at the primes dividing the base}\label{sec:base}

The arithmetic estimate at a prime dividing \(b\) concerns the
coefficients of \(\Delta_K(X)\). This is why we introduced \(X\)
before specializing at a hypothetical rational value. Write
\[
      G_K=K^2(K+1)-\frac{K(K+1)(K+2)}6=\tfrac56 K^3+O(K^2).
\]
\begin{lemma}\label{lem:base}
If \(p\mid b\), every coefficient of \(\Delta_K(X)\) has \(p\)-adic
valuation at least \(G_K v_p(b)\).
\end{lemma}
\begin{proof}
We use the divisibility argument of \cite[Proposition~3.1]{integer}.
Put \(r_a=w^{-a}=b^{2a}\) and \(F(s)=\prod_{a=1}^K(s-r_a)\), so that
\(D_K=(-1)^K b^{-K(K+1)}F\). The moments \(\nu_k\) have denominators
\(b^{2k+1}-1\). In \(\psi_n\) the two summands are
\[
       \frac{h b^n}{b^{2n}-1},\qquad
       \frac{2c b^{3n}}{(b^{2n}-1)^3}.
\]
Thus all \(\nu_k\) and \(S_a\) are \(p\)-integral, for either sign of
the weights. In dividing \(s^m\) by the monic \(F\) the polynomial
quotient is integral. The residue at \(r_a\) is \(r_a^m/F'(r_a)\),
and \(L_X((s-r_a)^{-1})=-b^{-a}(X-S_a)\).

Measure valuations temporarily in units of \(v_p(b)\). The factor
\(r_a-r_j\) contributes \(2\min(a,j)\), so \(F'(r_a)\) has valuation
\(2aK-a^2-a\). The \(a\)-th proper fraction after applying \(L_X\)
therefore has coefficient valuations at least
\[
          a^2-2a(K-m)\ \ge\ -(K-m)_+^2,\qquad x_+=\max(x,0).
\]
With \(m=i+j\), replacing \(F\) by \(D_K\) adds \(K(K+1)\) to this
bound. Convexity gives
\((K-i-j)_+^2\le((K-2i)_+^2+(K-2j)_+^2)/2\). Along any permutation
the total loss is consequently at most
\(\sum_{i=0}^{K-1}(K-2i)_+^2=K(K+1)(K+2)/6\). Each determinant term
has the claimed divisibility.
\end{proof}

\section{What happens when the poles meet}\label{sec:local}

To handle the other primes, replace \(t\) by an indeterminate \(\tau\)
in \eqref{eq:mom}--\eqref{eq:det}. Denote the result by
\(\Delta_{K,\tau}(X)\), so \(\Delta_K=\Delta_{K,1/b}\). Apart from
powers of \(\tau\), the denominators arise from \(1-\tau^{2k+1}\)
in a moment, \(1-\tau^{2n}\) in a partial sum, or differences between
the nodes \(r_a=\tau^{-2a}\). A polynomial quotient here has degree at
most \((2K-2)-K=K-2\), so only \(\nu_0,\ldots,\nu_{K-2}\) occur.
The leading coefficient of \(D_K\)
is a Laurent unit. All coefficients therefore belong to
\(\Z[\tau,\tau^{-1},\Phi_d(\tau)^{-1}:d\ge1]\), where \(\Phi_d\)
is the \(d\)-th cyclotomic polynomial \cite[Lemma~4.1]{mixed}.

Let \(C_K(\tau)\) be Krisman's common denominator for the pure cube
\cite[Theorem~5.1 and Corollary~5.3]{integer}. We give its exponents
explicitly in \eqref{eq:caps} below. The arithmetic assertion needed
for all \(c,h\) is
\begin{equation}\label{eq:clear}
             C_K(\tau)\Delta_{K,\tau}(X)\in\Z[\tau,\tau^{-1}][X].
\end{equation}
The geometric expansion and the simple-pole estimate used for the
cube in \cite[Section~9]{integer} suggest how to prove \eqref{eq:clear}
for the new moments. We bound the pole order at each primitive \(d\)-th root
\(\zeta\). Write \(\varpi=\tau/\zeta-1\) and let \(\ord_\varpi\) be the
order of a Laurent series at \(\varpi=0\). For polynomials in \(X\) take
the minimum order of the coefficients. Set \(e=\ord(\zeta^2)\), the
multiplicative order of \(\zeta^2\). Thus \(e=d\) for odd \(d\) and
\(e=d/2\) for even \(d\). The nodes
coincide at \(\tau=\zeta\) precisely when their indices agree modulo
\(e\). For \(1\le l\le e\) write
\[
      I_l=\{1\le a\le K:a\equiv l\pmod e\},\qquad m_l=|I_l|.
\]
Two distinct nodes in one cluster have difference of order one.
Nodes in different clusters have difference of order zero.
The partial sum \(S_a\) has pole order at most three and is regular
for \(a<e\). Each \(\nu_k\) has at most a simple pole, occurring only
if \(d\mid 2k+1\). Finally \(D_K/F\) is a unit at \(\zeta\), so we
may use the monic \(F\) in every local calculation.

\subsection{Finite differences at a root of even order}

At a root of even order every moment is regular. For an example take
\(\zeta=-1\). All nodes then coincide at \(s=1\), and \(\nu_k\)
reduces to \(-P(k)/2\). Applying \(L\) to \((s-1)^j\) takes the
\(j\)-th forward difference of this quadratic at \(k=0\). The value
is \(-c\) for \(j=2\) and zero for \(j=3\). Thus two powers of
vanishing can be lost. To bound the determinant we need to track each
further power. The following lemma tracks vanishing also
in the parameter \(\varpi\). Here \(L\) on polynomials means the
linear map specified by the formal moments \eqref{eq:mom}.

\begin{lemma}\label{lem:jets}
Let \(d\) be even, \(\mathcal O=\Q(\zeta)[[\varpi]]\), and \(q\in\mathcal O[s]\).
If \(q(\omega+\varpi Y)\) has order at least \(\lambda\ge0\) for every
\(e\)-th root of unity \(\omega\), where \(Y\) is an indeterminate and
\(\lambda\) an integer, then
\[
                   \ord_\varpi L(q)\ge\max(0,\lambda-2).
\]
\end{lemma}
\begin{proof}
Write \(q=\sum_{n\ge0}\varpi^n q_n(s)\). For \(n+j<\lambda\), the
coefficient of \(\varpi^{n+j}Y^j\) gives \(q_n^{(j)}(\omega)/j!=0\).
Hence \((s^e-1)^{\lambda-n}\) divides \(q_n\) for \(n<\lambda\).

Fix \(k\) modulo \(e\). The value \(\zeta^{2k+1}\) is constant on the
class and differs from one. Substitute
\(x=\zeta^{2k+1}(1+\varpi)^{2k+1}\) into \(x/(1-x)\). Its coefficient
at \(\varpi^r\) has degree at most \(r\) in \(k\). Indeed, the coefficient at
each order \(j\) of the increment in \(x\) is a constant times
\(\binom{2k+1}{j}\), and the orders in a product add to \(r\).
Multiplying by \(P(k)\) gives degree at most \(r+2\).
Now \([\varpi^r]L(s^k(s^e-1)^j)\) is the \(j\)-th forward difference,
with step \(e\), of this polynomial. It vanishes for \(j>r+2\).
Taking \(j=\lambda-n\) and using the divisibility of \(q_n\) kills
every coefficient of \(L(q)\) of order \(n+r<\lambda-2\). Regularity
of the moments gives the additional bound zero.
\end{proof}

We now show that for even \(d\) and \(e\le K\) the pole order of
\(\Delta_{K,\tau}\) is at most \(3K\). Use the monic basis
\(\phi_i(s)=\prod_{a=1}^i(s-r_a)\), \(0\le i<K\), in both rows
and columns of the determinant. For an entry with indices \(i,j\) put
\[
 n_l(i)=|I_l\cap[1,i]|,\qquad
 \lambda=\min_l\{n_l(i)+n_l(j)-m_l\}.
\]
In cluster \(l\), substitute \(s=\omega+\varpi Y\), where
\(\omega=\zeta^{-2l}\). Each factor from that cluster has order one
in \(\Q(\zeta)(Y)((\varpi))\), and each other factor has order zero.
Thus \(\phi_i\phi_j/F\) has order \(n_l(i)+n_l(j)-m_l\) there.
At each surviving node \(a\in I_l\) its residue has order one higher,
since \(F'(r_a)\) omits the factor \(s-r_a\). After division by
\(s-r_a\), that proper fraction has order at least \(\lambda\)
at every cluster. Subtracting all proper fractions leaves an integral
polynomial quotient \(q\) with the same lower bound at every cluster.
Lemma~\ref{lem:jets} gives \(\ord_\varpi L(q)\ge\lambda-2\) if
\(\lambda\ge0\), and regularity suffices if \(\lambda<0\). Each residue
also gives order at least \(\lambda-2\) after applying \(L_X\), since
\(L_X((s-r_a)^{-1})=-\tau^a(X-S_a)\) costs at most three orders.

We now sum the entry bounds using the row weights from Krisman's
proof of \cite[Theorem~5.1]{integer}. Set \(U_i=\min_l(n_l(i)-m_l/2)-1\).
The order of entry \(i,j\) is at least \(U_i+U_j\). Write
\(K=qe+s_0\), \(i=pe+a_0\) with \(0\le s_0,a_0<e\).
Cluster \(l\) has \(q+\mathbf1_{l\le s_0}\) nodes, of which
\(p+\mathbf1_{l\le a_0}\) occur among the first \(i\). Consequently
\[
 U_i+1=p-\frac q2-\frac12\mathbf1_{a_0<s_0}.
\]
Over \(0\le i<K\), the \(p\)'s sum to \(eq(q-1)/2+qs_0\) and the
indicators to \((q+1)s_0\). Hence \(\sum_i(U_i+1)=-K/2\).
Every determinant term has order at least \(2\sum_i U_i=-3K\).

\subsection{The constant moment at a root of odd order}

For odd \(d\) a polynomial quotient can contribute a simple pole.
We use a basis adapted to the individual clusters, as in
\cite[Proposition~4.3]{mixed} and \cite[Theorem~5.1]{integer}.
Assume \(e\le K\). If \(I_l=\{a_1<\cdots<a_m\}\), take
\[
  F_l(s)=\prod_{a\in I_l}(s-r_a),\qquad
  N_{l,j}(s)=\frac{F(s)}{F_l(s)}
       \prod_{i=m-j+1}^m(s-r_{a_i}),\quad 0\le j<m .
\]
These polynomials give a change of basis with unit determinant at
\(\zeta\). Indeed, modulo \(\varpi\), \(F/F_l\) vanishes on every other
cluster with its full multiplicity. At its own cluster it is a unit
modulo \((s-\zeta^{-2l})^m\). Multiplying it by the successive powers
of \(s-\zeta^{-2l}\) gives a basis of that quotient. The Chinese
remainder theorem gives the assertion.

For entries from different clusters \(F\) divides the product, so
there is only a polynomial term. For every entry the polynomial
quotient is integral and \(L\) sends it to a function of order at
least \(-1\). In a single cluster the residue of \(N_{l,j}N_{l,k}/F\)
at a surviving node has order \(j+k-(m-1)\). The tail at that node
can lower the order by three. There is one useful exception. If
\(l<e\) and \(\max(j,k)=m-1\), choosing the \emph{last} nodes in
the basis product leaves only \(a_1=l\). Its tail \(S_l\) is regular.

Let \(W_0\) be the total row and column weight for the proper fractions.
To cover the polynomial quotient's possible simple pole as well,
give every row and column weight at least \(1/2\). This gives \(W_1\).
For a cluster \(l\) of size \(m\), set
\[
  \gamma_{l,j}=
  \begin{cases}
     0,& l<e,\ j=m-1,\\
     m+2-2j,&\text{otherwise},
  \end{cases}
  \qquad W_f=\sum_{l=1}^e\sum_{j=0}^{m_l-1}\max(f,\gamma_{l,j})
       \quad(f=0,1).
\]
In \(W_1\) the weight of row \((l,j)\) and of its column is
\(H_{l,j}=\frac12\max(1,\gamma_{l,j})\). For an ordinary single-cluster
entry, \(H_{l,j}+H_{l,k}\ge m+2-j-k\), the pole order allowed for its
proper fraction.
In the exceptional case the surviving proper term is regular.
Summation along each permutation bounds the determinant's pole
order by \(2\sum_{l,j}H_{l,j}=W_1\).

At \(d=1\), the degree-zero moment \(\nu_0=h\tau/(1-\tau)\) has a
pole if \(h\ne0\). The coarse bound \(W_0+K-1\)
\cite[Proposition~4.3]{mixed} exceeds the cube allowance by one.
Here all \(K\) nodes form one cluster and no row is exceptional.
Only the rows with \(\gamma_{1,j}\le0\) gain weight, so the cube
allowance \(W_0+K-2\) suffices by the count
\begin{equation}\label{eq:rootone}
  W_1-W_0=\#\{0\le j<K:K+2-2j\le0\}
        =\left\lfloor\frac{K-2}{2}\right\rfloor\le K-2 .
\end{equation}

\subsection{Putting the local estimates together}

For odd \(d\ge3\), the first moment that can have a pole has index
\(k_0=(d-1)/2\). If a row polynomial has degree at most \(k_0\),
its product with any column polynomial has degree at most \(k_0+K-1\).
The quotient by \(F\) then has degree \(<k_0\), so all its moments
are regular. The matrix of simple poles contributed by the polynomial
quotients thus has rank at most \(\rho_d=\max(0,K-1-k_0)\).
When \(e\le K\), compute \(W_0,W_1\) from the clusters for the given
\(d\), at either parity.
In our notation the pure-cube denominator of \cite[Theorem~5.1]{integer}
is \(C_K(\tau)=\prod_{d\le2K}\Phi_d(\tau)^{M_{K,d}}\), where
\begin{equation}\label{eq:caps}
 M_{K,d}=
 \begin{cases}
  W_0+K-2,&d=1,\\
  \min(W_0,3K),& d\ \text{even},\ e\le K,\\
  \min(W_0+\rho_d,W_1),&d\ge3\ \text{odd},\ e\le K,\\
  0,&d\ \text{even},\ e>K,\\
  \rho_d,&d\ \text{odd},\ e>K .
 \end{cases}
\end{equation}
The bounds \(W_0\) at even order and \(W_0+\rho_d\) at odd order
\(d\ge3\) already hold for the mixed functional
\cite[Proposition~4.3]{mixed}. For \(e>K\) the nodes are distinct and
the last two bounds are \cite[Lemmas~4.1 and~4.4]{mixed}. For \(d>2K\)
there are no poles. Our even-order argument supplies \(3K\), and the
odd-order argument supplies \(W_1\), including \eqref{eq:rootone}.
Thus \(M_{K,d}\) bounds the pole order of every mixed determinant
coefficient. Since the only possible denominator factors apart from
\(\tau\) are the monic \(\Phi_d\), divisibility in \(\Q[\tau]\) by
their required powers gives divisibility in \(\Z[\tau]\) after clearing
a Laurent monomial. This proves \eqref{eq:clear}. The programs in
the \hyperref[sec:verification]{Verification section} check these bounds
at integer bases and with the base left as an indeterminate.

\subsection{The cost of the common denominator}

For fixed \(b\ge2\), Krisman's estimate for the exponents
in \eqref{eq:caps} gives
\begin{equation}\label{eq:cost}
 \log C_K(b)\le(C+o(1))K^3\log b,\qquad
 \pi^2 C=8I_e+4(I_o+\tfrac13).
\end{equation}
Krisman computes the even-order integral \(I_e=21/32\) and bounds
\(C\le1.0505756\) \cite[Section~6 and Proposition~6.5]{integer}.
For odd orders \(d\), put \(x=d/K\). The cyclotomic degrees
\(\varphi(d)=\deg\Phi_d\) give the limiting weight \((4/\pi^2)x\,dx\),
since their sum over odd \(d\le y\) is asymptotic to \(2y^2/\pi^2\).
When \(K<d\le2K\), \eqref{eq:caps} gives the exponent
\(\rho_d=K(1-x/2)-1/2\). Thus these orders supply the term
\(\int_1^2 x(1-x/2)\,dx=1/3\) in \eqref{eq:cost}.

The remaining integral \(I_o\) comes from odd orders \(d\le K\).
Write \(K=md+s\), \(0\le s<d\). Of the \(d\) clusters, \(d-s\) have
size \(m\) and \(s\) have size \(m+1\). For a cluster \(l<e\) of size
\(m\), the contributions to \(W_0,W_1\) are
\[
 c_m=\sum_{j=0}^{m-2}\max(0,m+2-2j),\qquad
 \widetilde c_m=1+\sum_{j=0}^{m-2}\max(1,m+2-2j).
\]
The counts divided by \(K\) are \((m+1)x-1\) and \(1-mx\), both
linear in \(x\). At \(x=1/m\) all clusters have size \(m\).
The ordinary cluster weights thus give linear interpolants \(g,\widetilde g\)
with respective values \(c_m/m,\widetilde c_m/m\) at these nodes.
The exceptional cluster \(l=e\) changes each normalized total by at most
\(3/K\) \cite[Lemma~6.1]{integer}.
The minimum in the odd-order exponent of \eqref{eq:caps} gives
\[
 I_o=\int_0^1 x\min\!\big(g(x)+1-x/2,\widetilde g(x)\big)\,dx .
\]
On \([1/3,1]\) the first three nodes give \(g(x)=4-4x\) and
\(\widetilde g(x)=4-3x\). The two branches of the minimum cross at
\(2/3\), so this part of the integral is
\[
 \int_{1/3}^{2/3}(4-3x)x\,dx
 +\int_{2/3}^{1}(5-\tfrac92x)x\,dx=\frac{20}{27}.
\]
For \(m=3\) the difference \(\widetilde c_m-c_m\) is \(1\).
For \(m\ge4\) it is \(\lfloor(m-2)/2\rfloor\), by counting the terms
raised to \(1\). Thus \(\widetilde g-g\le1/2\) at every node
\(1/m\le1/3\) and throughout \((0,1/3]\) by interpolation.
Since \(1-x/2\ge5/6\) there, the minimum is \(\widetilde g\).

We now integrate \(x\widetilde g(x)\) on \((0,1/3]\).
Write \(\epsilon_m=(-1)^m\). Summing the cluster weights for even
and odd \(m\) gives the node value
\[
 y_m=\widetilde g(1/m)=\frac m4+2+\frac{7+\epsilon_m}{8m}
 \qquad(m\ge3).
\]
On \([a,z]=[1/(m+1),1/m]\), integration of the affine interpolant gives
\[
 T_m=\int_a^z x\widetilde g(x)\,dx
    =\frac{z-a}{6}\big((2a+z)y_{m+1}+(a+2z)y_m\big).
\]
Substituting \(y_m,y_{m+1}\) and collecting terms gives a telescoping sum
\[
 T_m=R_m-R_{m+1}+\frac{1-\epsilon_m}{12m^2},\qquad
 R_m=\frac1{6m}+\frac{23+\epsilon_m}{24m^2}
                  +\frac{7+\epsilon_m}{24m^3}.
\]
The \hyperref[sec:verification]{audit program} checks this identity
after clearing denominators for each parity of \(m\).
Since \(R_3=1/6\) and \(R_m\to0\), only the odd reciprocal squares
contribute to the remaining series. Their sum over all positive odd
integers is \(\pi^2/8\), so
\[
 \int_0^{1/3}x\widetilde g(x)\,dx=\sum_{m\ge3}T_m
   =\frac16+\frac16\left(\frac{\pi^2}{8}-1\right)=\frac{\pi^2}{48}.
\]
Adding the two integrals and substituting into \eqref{eq:cost} gives
\begin{equation}\label{eq:exact-cost}
 I_o=\frac{20}{27}+\frac{\pi^2}{48},\qquad
 C=\frac1{12}+\frac{1031}{108\pi^2}<\frac{19}{18}.
\end{equation}
The strict inequality is equivalent to \(\pi^2>1031/105\), which
follows from \(\pi>3.14\). Numerically \(C\approx1.05057537347\),
leaving a margin of \(19/18-C\approx0.00498018208\).

\section{Proof of Theorem~\texorpdfstring{\ref*{thm:main}}{1}}\label{sec:finish}

\begin{proof}
Suppose \(1,A_b,B_b\) satisfy a nontrivial rational relation. Clearing
denominators gives integers \(u,v\), not both zero, for which
\(\xi=uA_b+vB_b=a/m\) with \(a\in\Z\), \(m\ge1\).
By cyclotomic reciprocity, \(C_K(1/b)\) and \(C_K(b)\) differ by a
signed power of \(b\). Evaluating \eqref{eq:clear} at \(1/b\) therefore
puts every coefficient of \(C_K(b)\Delta_K(X)\) in \(\Z[1/b]\).
At the primes dividing \(b\), Lemma~\ref{lem:base} allows division by
\(b^{G_K}\). The resulting polynomial has integer coefficients and
degree at most \(K\), so
\[
     Y_K=m^K C_K(b)b^{-G_K}\Delta_K(a/m)\in\Z .
\]
Infinitely many \(Y_K\) are nonzero by \eqref{eq:nonzero}.
The fixed denominator \(m\) costs only \(K\log m\). Combining
\eqref{eq:real} and \eqref{eq:cost} along these indices gives
\[
     \log |Y_K|\le
       \big(C-\tfrac56-\tfrac29+o(1)\big)K^3\log b .
\]
By \eqref{eq:exact-cost}, \(C<5/6+2/9=19/18\).
Thus eventually \(0<|Y_K|<1\), a contradiction.
This proves independence. In particular \(u=0,v=1,b=2\) gives the
irrationality of the square-weighted sum that opened the paper.
\end{proof}

\clearpage
\section*{Verification}\label{sec:verification}

An independent AI audit of the December 2 draft found no gap in the
written proof of Theorem~\ref{thm:main}. It checked the cited decay and
nonvanishing arguments at \(t=1/b\) and the denominator bounds for
arbitrary signed mixtures. From the root of the source bundle,
\texttt{make check} runs the following programs. The last two use Python-FLINT.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \texttt{checks/check\_mixed.py} checks all 693 coefficient
divisibilities in 111 determinant polynomials at bases \(2,3,6\), and
the finite differences in Lemma~\ref{lem:jets}.
\item \texttt{checks/check\_symbolic.py} computes 25 determinants over
the rational function field in the base, including their pole orders
at \(1\), and checks 100 integer-base specializations.
\item \texttt{checks/independent\_checks.py} uses the basis \(F(s)/(s-r_a)\)
to reproduce both determinant calculations. Three further examples at
\(b=12\) bring the coefficient count to 716. It also checks the
telescoping identity leading to \eqref{eq:exact-cost} as a polynomial
identity for each parity of \(m\).
\end{itemize}


{\small
\begin{thebibliography}{10}
\setlength{\itemsep}{2pt}
\bibitem{borwein} P.~B.~Borwein, On the irrationality of
\(\sum (1/(q^n+r))\), \emph{J. Number Theory} \textbf{37} (1991), 253--259.
\href{https://doi.org/10.1016/S0022-314X(05)80041-1}{doi:10.1016/S0022-314X(05)80041-1}.
\bibitem{bv} P.~Bundschuh and K.~Väänänen,
Linear independence of certain Lambert and allied series,
\emph{Acta Arith.} \textbf{120} (2005), 197--209.
\href{https://doi.org/10.4064/aa120-2-7}{doi:10.4064/aa120-2-7}.
\bibitem{kratt} C.~Krattenthaler,
A determinant identity for moments of orthogonal polynomials that
implies Uvarov's formula for the orthogonal polynomials of rationally
related densities (2021).
\href{https://arxiv.org/abs/2103.03969}{arXiv:2103.03969}.
\bibitem{mixed} S.~Krisman,
Linear independence of reciprocal and reciprocal-cube sums of Lucas
sequences (2026).
\href{https://hexagonmath.org/2611.00702v1}{Hexagon 2611.00702v1}.
\bibitem{integer} S.~Krisman,
The series \(\sum_{n\ge1}b^{3n}/(b^{2n}-1)^3\) is irrational for every
integer \(b\ge2\) (2026).
\href{https://hexagonmath.org/2612.00128v1}{Hexagon 2612.00128v1}.
\bibitem{mersenne} twinheterodox,
The sum of the reciprocal Mersenne cubes is irrational (2026).
\href{https://hexagonmath.org/2611.00643v1}{Hexagon 2611.00643v1}.
\bibitem{uplift} uplift-universal-inc,
Irrationality of the Lambert-series value \(\zeta_{1/p}(3)\),
research draft, October 12, 2026.
\href{https://github.com/uplift-universal-inc/qzeta_3-irrationality/blob/main/paper/main.pdf}{Author's manuscript}.
\bibitem{uvarov} V.~B.~Uvarov, The connection between systems of
polynomials orthogonal with respect to different distribution functions,
\emph{USSR Comput. Math. Math. Phys.} \textbf{9} (1969), no.~6, 25--36.
\href{https://doi.org/10.1016/0041-5553(69)90124-4}{doi:10.1016/0041-5553(69)90124-4}.
\bibitem{zlog} W.~Zudilin, Approximations to \(q\)-logarithms and
\(q\)-dilogarithms, with applications to \(q\)-zeta values,
\emph{J. Math. Sci. (N.Y.)} \textbf{137} (2006), 4673--4683.
\href{https://doi.org/10.1007/s10958-006-0263-y}{doi:10.1007/s10958-006-0263-y}.
\bibitem{zgen} W.~Zudilin, On the irrationality of generalized
\(q\)-logarithm, \emph{Res. Number Theory} \textbf{2} (2016), article~15.
\href{https://doi.org/10.1007/s40993-016-0042-x}{doi:10.1007/s40993-016-0042-x}.
\end{thebibliography}}
\end{document}